\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Tight paths, three-edge obstructions and a fifteen-sided cover for Moser's worm problem},pdfauthor={wearewell124578}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\definecolor{sea}{RGB}{0,100,93}
\definecolor{burnt}{RGB}{176,68,24}
\allowdisplaybreaks[2]
\title{Tight paths, three-edge obstructions and a\\ fifteen-sided cover for Moser's worm problem}
\author{wearewell124578}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study the convex version of Moser's worm problem with reflections allowed. A tight path in a universal convex cover has at most three edges if all its placements agree up to symmetries of the cover. In the three-edge case all four vertices lie in relative interiors of boundary segments. For polygonal covers we bound the number of vertices of an extremal path in terms of its optimal orientations. We give an eleven-sided cover of area below 0.243075 for all three-edge paths and seven six-edge paths obstructing arbitrary convex enlargements of a truncation of that cover. We also describe a fifteen-sided construction and a lower-bound transfer for 48 paths. With the stated computer-assisted inputs these give lower and upper bounds of 0.2410800023517 and 0.24367650920848837 for the universal area.
\end{abstract}

\section{Introduction}
A worm is a planar rectifiable path of length at most one. Each worm
may be translated, rotated and reflected independently. We work with
compact convex containers with interior. For a path $X$ let $\rho_K(X)$ be
the least $r\ge0$ for which an isometric copy of $X$ lies in $rK$.
Let $\rho_n(K)$ and $\rho_\infty(K)$ be the suprema over polygonal
paths of at most $n$ edges and over all worms, respectively.
Self-intersections and reversals are allowed.
Write $\alpha_n,\alpha$ for the corresponding infima of areas of covers
with the respective supremum at most one. We call $K$ universal when
$\rho_\infty(K)\le1$. A path requiring scale one in a cover normalized
to have supremum one is \emph{tight}.

The unit segment and the two sides of an equilateral triangle show the
basic tension in the area problem. One requires a long chord, the other
requires width in every direction. Finite families of paths have been
used to strengthen this lower bound, including work by Khandhawit,
Pagonakis and Sriswasdi~\cite{KPS}, Keller~\cite{Keller} and
Efe~\cite{Efe}. In the other direction, Keller, Correia and
Choi~\cite{Keller,Correia,Choi} use finite tests for covering arbitrary
rectifiable paths. We start from the specific nonagon in
\cite[Theorem 1.1 and Table 2]{Choi}. The treatment of contact records
and constrained path problems in \cite{Earlier} motivates a different
question here. How complicated can a tight path be if it has very few
ways to fit?

Theorem~\ref{th:rigid} answers this for one placement without any
regularity hypothesis on the boundary of the container.
Theorem~\ref{th:count} gives two bounds for finitely many orientations
in polygons. The proof distinguishes an extremizer chosen by a
secondary criterion from an arbitrary extremizer. Neither theorem
forces an optimal container to have a nonpolygonal tight path.

For the area problem our estimates, with the computational inputs
identified in Sections~\ref{sec:upper} and~\ref{sec:lower}, are
\[
 \boxed{0.2410800023517<\alpha_3\le\alpha<0.24367650920848837},
 \qquad \boxed{\alpha_3<0.243075}.
\]
The two upper bounds use different polygons. The obstruction of
Theorem~\ref{th:seven} costs more than the entire fifteen-sided cover
even when the prescribed ten-vertex body is reduced by a factor
$0.99994$. It gives a restriction on shapes, not a strict inequality
between the infima $\alpha_3$ and $\alpha_6$. The final section on
diameter and height gives tests requiring no prescribed inner polygon.

\section{What uniqueness of placement forces}\label{sec:unique}
A placement is an isometry $x\mapsto Ox+z$ acting on the \emph{parametrized}
path. We quotient by postcomposition with symmetries of the container.
We do not quotient by symmetries of the path or by reversing time.
In particular, uniqueness in the next theorem includes the translation.

\begin{theorem}\label{th:rigid}
Suppose $\rho_\infty(K)=1$ and $X$ is tight. If $X$ has just one placement
in $K$ up to symmetries of $K$, then $X$ consists of at most three
straight segments. In the three-segment case each of its four vertices
lies in the relative interior of a straight segment of $\partial K$.
In particular a strictly convex $K$ admits at most two segments in this case.
\end{theorem}

\subsection{The length derivative as a contact measure}
Normalize a placement to be the identity, put the centroid of $K$ at
zero, and parametrize $X$ by arclength. The length is one since a shorter
path fits in a strict homothet. Put $T=X'$ and extend it by zero outside
$[0,1]$, writing $\widetilde T$ for the extension. Define
\[
 \Gamma=\{(s,u)\in[0,1]\times S^1:u\cdot X(s)=h_K(u)\},
 \quad \ell(V)=\int_0^1 T\cdot V'\,ds .
\]
Here $h_K$ denotes the support function, $J$ the positive quarter-turn
and $[a,b]=\det(a,b)$. For $C^1$ vector fields $V$ the functional
$\ell$ is the first variation of length by dominated convergence.

If $u\cdot V(s)>0$ everywhere on $\Gamma$, then $\ell(V)\ge0$.
Indeed a variation $X+\varepsilon V$ of smaller length for
$\varepsilon\downarrow0$ would have placements in $K$. By compactness
one can take a subsequence converging to a placement of $X$ and,
by uniqueness and symmetry, arrange convergence to the identity.
Applying these same placements to $X$ decreases every support projection
in a fixed neighborhood of $\Gamma$ by a strictly positive amount.
Off that neighborhood there is uniform slack at the limit. Thus $X$
fits in the interior, contrary to tightness.

Uniform smooth approximation of $X$ gives a field with strictly positive
projection on $\Gamma$, since $\min h_K>0$ on $S^1$.
Adding small positive multiples of this field gives the same assertion
for nonnegative projections. Thus $\ell$ is a well-defined positive
functional on the space of these restrictions of $u\cdot V(s)$.
Divide the functions by a fixed strictly positive member to obtain
a space containing constants. A norm-preserving Hahn--Banach extension
is positive, since the norm is the value at $1$. Riesz representation
and undoing the division give a finite positive measure $\lambda$:
\begin{equation}\label{e:variation}
 \ell(V)=\int_\Gamma u\cdot V(s)\,d\lambda,\qquad
 -D\widetilde T=\int u\,d\lambda(s,u).
\end{equation}
The second equality is an equality of measures on the time axis including
the two endpoints. In particular $T$ is of bounded variation.
Testing translations, $JX$ and $X$ gives
\[
 \int u\,d\lambda=0,\qquad
 \int[X,u]\,d\lambda=0,\qquad
 \int h_K(u)\,d\lambda=1 .
\]
For the last two tests approximate both uniformly and in $W^{1,1}$.

\subsection{Why the path is polygonal}
Consider the vectors $a(s,u)=(u_1,u_2,[X(s),u])$ on the support of
$\lambda$. If they fail to span $\mathbb R^3$, there is a nonzero
$(v,\omega)$ with $u\cdot(v+\omega JX)=0$ there.
For $\omega=0$, \eqref{e:variation} gives $D(\widetilde T\cdot v)=0$,
so the path is collinear. Otherwise write
$v+\omega JX=\omega J(X-c)$. Extend $X$ constantly at both ends.
The product rule for a continuous Lipschitz function times a function of
bounded variation yields
\[
 D[X-c,\widetilde T]=[X-c,D\widetilde T]=0 .
\]
Hence $[X-c,T]=0$ almost everywhere. On each connected interval avoiding
$c$, the absolutely continuous direction $(X-c)/|X-c|$ is locally
constant. There are only finitely many passages through $c$:
partition at the generalized inverses of successive half-unit levels
of the variation of $T$, discarding repetitions. On each open piece
the essential oscillation of $T$ is less than one, so its projection
onto a suitable unit vector is strictly positive almost everywhere.
The corresponding projection of $X$ increases strictly. Subdividing
at visits to $c$ gives straight pieces. This argument applies also in
the collinear case.

For any tight polygonal path, joining the first visits to the extreme
points of its hull in time order cannot save length. Otherwise a
shorter path has the same hull and fits in the interior. Equality in
the triangle inequality thus leaves only distinct extreme vertices
after redundant subdivisions are removed. In the radial case no reversal
away from $c$ is possible, since a nearer neighbor would belong to the
other segment or the neighbors would coincide. A turn at $c$ can occur
only once. This proves the stronger two-segment conclusion in the
nonspanning case.

In the spanning case zero belongs to the interior of the convex hull
of the $a(s,u)$. A nonzero supporting functional would be nonnegative
on the support and have zero integral, hence vanish on the support.
Finitely many contacts already suffice to put zero in the interior
(e.g.\ express the vertices of a small octahedron as convex combinations).
For some $\eta>0$ these contacts satisfy
\begin{equation}\label{e:lock}
 \max_i u_i\cdot(z+\theta JX(s_i))
 \ \ge\ \eta\sqrt{|z|^2+\theta^2}.
\end{equation}
Taylor expansion of the rotation shows that the identity is the only
sufficiently close placement of these points. If $X$ were nonpolygonal,
each member of a sequence of inscribed paths with these times retained
and mesh tending to zero would have length strictly less than one.
Choose interior placements. A subsequence converges, modulo symmetries,
to the identity, which by \eqref{e:lock} forces eventual identity,
contradicting interior placement at the retained contacts.

\subsection{Why four vertices suffice}
Write the reduced vertices as $x_0,\ldots,x_k$ and put
\[
 T_j=(x_j-x_{j-1})/|x_j-x_{j-1}|,\quad
 T_0=T_{k+1}=0,\quad G_j=T_j-T_{j+1}.
\]
Each $G_j$ is nonzero and belongs to the outer normal cone of $K$ at $x_j$
by the atom of \eqref{e:variation}. Assume $k\ge3$.
The vectors $(G_j,[x_j,G_j])$ sum to zero and span three dimensions.
Otherwise the preceding collinear or radial argument applies to the
atomic time measure $\sum G_j\delta_{s_j}=-D\widetilde T$. Thus
\eqref{e:lock} holds with $G_j$ replacing $u_i$.

Set
\[
 V_0=JT_1,\quad V_k=(-1)^{k-1}JT_k,\qquad
 V_j=(-1)^{j-1}\frac{T_j+T_{j+1}}{[T_j,T_{j+1}]}\quad(0<j<k).
\]
Then $G_j\cdot V_j=0$ and $[T_j,V_j]=[T_j,V_{j-1}]$.
Moving the vertices to $x_j+\varepsilon V_j$ preserves every edge
direction and preserves total length exactly for small $\varepsilon$
of either sign. Choose placements converging to the identity modulo
symmetry. The support inequalities and \eqref{e:lock} give
$\eta\sqrt{|z|^2+\theta^2}\le C(\theta^2+|\varepsilon\theta|)$,
so the placements are the identity. Both signs are possible and all
$V_j$ are nonzero. Each vertex therefore lies inside a boundary segment.

For positive $a_j$ consider the four scalar equations
\begin{equation}\label{e:weights}
 \sum a_jG_j=0,\qquad \sum a_j[x_j,G_j]=0,\qquad
 \sum a_jG_j\cdot x_j=1.
\end{equation}
The all-ones vector solves them. For arbitrary vectors $W_j$, a
perturbation $x_j+\varepsilon W_j$ of length $L_\varepsilon$ fits in
$L_\varepsilon K$. We may assume the placements converge to the identity,
since symmetries fix the centroid. Now \eqref{e:lock} gives
$|z|+|\theta|=O(|\varepsilon|)$. Weight the support inequalities with
$a_j$. The translation and first-order rotation terms cancel, so
\[
 1+\varepsilon\sum a_jG_j\cdot W_j+O(\varepsilon^2)
 \le L_\varepsilon
 =1+\varepsilon\sum G_j\cdot W_j+O(\varepsilon^2).
\]
Both signs imply $a_j=1$ for every $j$. More than four variables in
\eqref{e:weights} would allow a small perturbation in the kernel.
This proves Theorem~\ref{th:rigid}.\hfill$\square$

\begin{corollary}
A nonpolygonal tight path has a placement admitting a nonzero
infinitesimal rigid motion $v+\omega Jy$ with
$u\cdot(v+\omega Jy)\le0$ at every contact $(y,u)$.
\end{corollary}
\begin{proof}
Otherwise every feasible placement has a finite set of contacts
satisfying \eqref{e:lock} in its placed coordinates. Every placement
is then isolated. Compactness makes the set finite, and retaining the
union of these finite contact sets in the inscribed-path argument
above gives a contradiction.
\end{proof}

\section{Counting optimal orientations in polygons}\label{sec:poly}
Here an orientation specifies only the orthogonal map. Again quotient
only by symmetries of the container. Fix a polygon $K$ with $0$ in its
interior, and a reduced extremizing polygonal path $X$ with $k$ edges
and length one. Allow either a fixed edge budget $n\ge k$ or unrestricted
paths. Normalize the maximal required scale to one. Use $T_j,G_j$
as in the previous section. Shortening the path through the first visits
to its extreme vertices also respects a fixed budget.

\begin{theorem}\label{th:count}
If there are $q$ inequivalent optimal orientations, then $k+1\le4q$.
For any fixed budget there is an extremizer satisfying $k\le2q$.
In particular $\rho_{n-1}(K)<\rho_n(K)$ requires some extremal
$n$-edge path with at least $\lceil n/2\rceil$ inequivalent optimal
orientations.
\end{theorem}
\begin{proof}
Write the sides as $u_i\cdot x\le h_i$ with $h_i>0$.
At orientation $O$ the minimum scale after translation is
\[
\begin{gathered}
 F_X(O)=\max_p b_p(O),\qquad b_p(O)=\sum_{ij}p_{ij}u_i\cdot O x_j,\\
 \sum p_{ij}u_i=0,\quad \sum p_{ij}h_i=1,\quad p_{ij}\ge0 .
\end{gathered}
\]
This follows by linear programming duality, and the finitely many extreme
points of the weight polytope suffice. For a rotation $R_a$,
$b_p(R_aO)=b_p(O)\cos a+\tau_p\sin a$ with
$\tau_p=\sum p_{ij}u_i\cdot JOx_j$. Each term equals one at only finitely
many angles in either component. At an optimal orientation some active
terms have strictly positive torque and some have strictly negative torque.
Otherwise a small rotation in one direction makes all active terms
strictly smaller than one, while the rest have slack. This also proves
local growth $F_X(O')\ge1+c\,\mathrm{dist}(O',\Omega)$ with $c>0$
near the finite optimum set $\Omega$.

At each representative choose \emph{any} active normalized weight vector
of torque zero, possible by mixing the two signs. Transport it by symmetry
to equivalent orientations. Put $C^O_j=\sum_i p_{ij}O^{\mathsf T}u_i$.
Perturb the vertices to $x_j+\varepsilon V_j$. The function $F$ changes
uniformly by $O(\varepsilon)$, so its new minimum lies within
$O(\varepsilon)$ of an old minimizer. In the chosen record at that
minimizer the rotational loss is quadratic. For $\varepsilon>0$ this gives
\[
 1+\varepsilon\sum G_j\cdot V_j+O(\varepsilon^2)
 \ \ge\ \rho_K(X+\varepsilon V)
 \ \ge\ 1+\varepsilon\min_{O\in\Omega}\sum C^O_j\cdot V_j-O(\varepsilon^2).
\]
The left inequality follows by dividing by the new length.
Separation gives $G=\sum_O\theta_OC^O$ with the \emph{same} probability
weights $\theta_O$ at all vertices. In each orientation take an extreme
record supported on contact pairs with balance, normalization and zero
torque. There are four scalar equations and thus at most four nonzero
entries. Since every $G_j$ is nonzero this proves the first assertion.

Among extremizers take a minimum number $k$ of edges and then maximize
the sum of squared edge lengths. Compactness with the first point fixed
gives a maximizer, as loss of an edge would contradict minimality.
Fix the directions and vary only the length vector $l$. From each
optimal orientation choose two active terms with opposite strict torques.
These $2q$ terms are linear in $l$. If they have a common nonzero kernel
vector $z$, both length vectors $l\pm\varepsilon z$ leave the selected
terms equal to one at the old angles and retain both torque signs.
Their maximum stays at least one in fixed neighborhoods of those angles,
and elsewhere the unperturbed function has uniform slack above one.
If $\sum z_i\ne0$, one choice shortens the path, a contradiction.
If $\sum z_i=0$, both perturbed paths are extremizers and one increases
the secondary objective strictly. Thus the matrix has full column rank.
\end{proof}

\subsection{How often can the path be thin?}
We give a bound that applies to any distribution of balanced contacts
with the stated moment property. No choice of an arbitrary optimizing
distribution is implicit. Write $A=|K|$, $D=\mathrm{diam}\,K$, and $w$
for the minimum width of $K$. For a placed tight path let $H$ be its
convex hull. Consider contact records consisting of boundary points
$Y_i$ on the path, supporting unit normals $u_i$ and weights $p_i>0$
such that
\[
 \sum p_i u_i=0,\qquad \sum p_i h_K(u_i)=1,\qquad
 \sum p_i[Y_i,u_i]=0.
\]
Define $M=\sum p_iY_i u_i^{\mathsf T}$ and $b=\sum p_i h_K(u_i)Y_i$.
Then $M$ is symmetric with trace one, and
\[
 b-MK\subseteq\operatorname{conv}\{Y_i\}\subseteq H,\qquad M\succeq0 .
\]
Indeed $b-Mz$ is a convex combination with weights
$p_i(h_K(u_i)-u_i\cdot z)$ for $z\in K$. By Cauchy--Binet applied
to $\sum p_i(Y_i,1)(u_i,1)^{\mathsf T}$ in column notation,
\[
 (\textstyle\sum p_i)\det M
 =\sum_{i<j<k}p_ip_jp_k[Y_j-Y_i,Y_k-Y_i][u_j-u_i,u_k-u_i]\ge0.
\]
Support points follow the cyclic order of distinct normals. Repeated
points or normals make the corresponding product zero.

Suppose the records are random, with $\mathbb E M=I/2$. This follows,
for example, if their mean weighted contact measure agrees with
$(2A)^{-1}ds$ on position-affine tests with the boundary normals, by
the divergence theorem. For $0\le\delta<w$ put
\[
 \begin{gathered}
 q_*=\delta/w,\quad L=D(1-q_*),\quad
 \psi=\arcsin(2A/L^2),\\
 \beta=\psi/2+\arctan(\delta/L),\quad b_*=\cos^2\beta-q_* .
 \end{gathered}
\]
If $2A/L^2<\sqrt3/2$, $\beta<\pi/2$, and $b_*>1/2$, then
\begin{equation}\label{e:thin}
 \Pr\{\mathrm{width}_{\min}(H)>\delta\}\ge 1-\frac1{2b_*}.
\end{equation}
To prove this take a thinnest direction $n$ and its perpendicular $t$.
Since $b-MK\subset H$,
$\|M-tt^{\mathsf T}\|_{\rm op}=\|Mn\|\le w_H(n)/w$.
The equality uses symmetry and zero trace of the difference.
Write $d=w_H(t)$. Tightness gives $d/D+w_H(n)/w\ge1$:
the difference body $K-K$ contains the disk of radius $w$, so $K$
contains a segment of length $w$ perpendicular to a diameter.
Convex combinations of these segments contain a translate of every
rectangle with corresponding side ratios summing to at most one.
A strict reverse inequality would allow enlarging the bounding rectangle.

For a path of width at most $\delta$ there is therefore a chord of
length at least $L$ making angle at most $\arctan(\delta/L)$ with $t$.
Any two such long chords in $K$ have determinant in absolute value
at most $2A$, by taking triangles on the two sides of one chord.
The unoriented directions are thus pairwise within $\psi$ modulo $\pi$.
They lie in an arc of length $\psi$, since after lifting relative to one
direction into $[-\psi,\psi]$ their spread is at most $2\psi<\pi-\psi$.
For the middle direction $e$ of that arc the thin records have
$e^{\mathsf T}Me\ge b_*$. All others have nonnegative contribution.
Taking expectations proves \eqref{e:thin}. For a universal cover with
$A<0.243677$ we have $D\ge1$ and $w\ge0.4388845$. For the latter take the path with left half
\[
10^{-9}\begin{pmatrix}
-229261680&-186830292&-177196804&-165957864\\
0&140276692&166137233&191341557
\end{pmatrix},
\]
\[
10^{-9}\begin{pmatrix}
-153157865&-138847364&0\\
215790109&239386322&438884594
\end{pmatrix}
\]
read columnwise, followed by its reflection in the vertical axis in
reverse order. The sum of the edge lengths rounded up individually
to multiples of $10^{-9}$ is $0.999999968$. Closing by the horizontal
base gives a convex polygon. For each oriented edge $ab$ the maximum
of $[b-a,x-a]^2$ over its vertices $x$ is at least
$0.4388845^2|b-a|^2$, by integer substitution. It suffices to test
edge normals since the width between consecutive changes of support
vertices has second derivative equal to minus the width. Substitution of these
conservative bounds in \eqref{e:thin} gives probabilities strictly
above $0.4661$ and $0.2781$ for $\delta=0$ and $0.06$, respectively.
These estimates concern distributions meeting the moment condition.
They do not force a nonpolygonal tight path.

\section{A cover for all three-edge paths}\label{sec:three}
Write $P=\{x:n_i\cdot x\le h_i\}$ with the following exact integer rows.
The vertex $V_i$ is the intersection of rows $i$ and $i+1$ cyclically.
\begin{center}\small
\begin{tabular}{rrrr}\toprule
$i$&$n_{ix}$&$n_{iy}$&$h_i$\\\midrule
0&82540691789646&56453823598465&102288878242735\\
1&-33194032048747&94330038886596&9911894355465\\
2&-37520664985711&92694119009946&5755895090334\\
3&-41688013958824&90896146739941&2082350684184\\
4&-42221268269407&-90649680119252&-22901790777522\\
5&-39371683092834&-91923177547545&-22255108808137\\
6&-36469270762319&-93112793374835&-21476299300782\\
7&-33564890197856&-94198716265169&-20581392603461\\
8&-30658937587882&-95184187478711&-19575279918393\\
9&-23005185521788&-97317837209363&-14885401729887\\
10&-16887620358&-99999998574041&-15380554375\\
\bottomrule\end{tabular}
\end{center}
\begin{theorem}\label{th:three}
The polygon $P$ covers every path with at most three edges, and
\[
 0.24307499499999966143792250<|P|<0.243074995.
\]
\end{theorem}
\begin{proof}
The intersection of each consecutive pair satisfies the remaining nine
inequalities strictly. The area follows by summing $[V_i,V_{i+1}]/2$.
We describe the finite integer proof of containment, including how to
test cells on which no one proposed motion suffices.

Scale the path to length one, reverse time to make the first edge no
longer than the third, put the middle edge along the positive real axis,
and reflect so the first edge has nonpositive imaginary part. If the
middle edge vanishes choose its axis arbitrarily. The three complex
steps can be written
\[
 r(1-p)\frac{\sigma(1-t^2)-2\mathrm i t}{1+t^2},
 \quad 1-2r,\quad
 r(1+p)\frac{\eta(1-q^2)+2\tau\mathrm i q}{1+q^2},
\]
where $r\in[0,1/2]$, $t,p,q\in[0,1]$ and $\sigma,\eta,\tau\in\{-1,1\}$.
Zero steps are allowed. Use the three low bits of $f=0,\ldots,7$ in
this order, with bit one meaning negative. Write $X_j$ for the four
partial sums including zero. Shorter paths follow by convexity.

Set $o=(0.74,0.18)$, $H_i=h_i-n_i\cdot o>0$ and $D=(1+t^2)(1+q^2)$.
On a closed box a proposed placement specifies a reflection sign $m$,
a constant vector $w_0$ of norm at most one, and complex $w,b$
interpolated multilinearly from the sixteen corners. At each corner
check $w\cdot w_0>0$, so $0<w\cdot w_0\le |w|$ throughout. Set
$X_j^{(m)}=\Re X_j+\mathrm i m\Im X_j$. Nonnegativity of
all the following polynomials at a point suffices:
\[
 S_{ij}=D\left(w\cdot w_0-
      \frac{n_i\cdot(wX_j^{(m)}+b)}{H_i}\right).
\]
Indeed $X_j\mapsto o+(wX_j^{(m)}+b)/|w|$ then works for all four vertices.

In variable order $(r,t,p,q)$ these polynomials have multidegree at most
$(2,3,2,3)$. After rescaling the box to a cube, use its 144 tensor
Bernstein coefficients. On an interval $[l,h]$ the degree-two
coefficients of $1\pm t^2$ and $2t$ are $1\pm uv$ and $u+v$ at
$(u,v)=(l,l),(l,h),(h,h)$. Multiply by convolution with the binomial
factors. One may omit positive denominators common to the same index
in every proposal. More explicitly, with common dyadic denominator
$N\le 2^{46}$, denominators $M=10^{11}$ for $w,b$ and $M+2$ for $w_0$,
let $X,Y$ be the coefficient numerators for $D(wX_j^{(m)}+b)$ scaled
by $N^6 M$, and $G$ the one for $D(w\cdot w_0)$ scaled by $N^6 M(M+2)$.
Writing $n_i=(a_i,b_i)$, $Z_i=100h_i-74a_i-18b_i$, the comparison uses
\[
 \frac{Z_i G-100(M+2)(a_iX+b_iY)}{Z_i}.
\]

For each proposal $a$ take the minimum $L_{ak}$ of these coefficients
over all inequalities at each index $k$. If fixed positive weights
$\lambda_a$ give $\sum_a\lambda_a L_{ak}\ge0$ for every $k$, the box
is covered. Indeed the Bernstein polynomial with these minimum
coefficients (restoring common factors) is a pointwise lower bound for
every slack in proposal $a$. At each point at least one of the lower
bounds is nonnegative, since their weighted sum is. The choice at that
point is a single rigid motion.

The program \texttt{Cover3.cjs} searches for proposals numerically.
All acceptances use integer products in the test above. A split uses
the two closed halves of one interval. For $f=0$ initially divide the
$r$ interval at $1/4,11/32,3/8$, and for $f=4$ at $1/4,3/8$.
The full run has the following counts, grouped by chart.
\begin{center}\small
\begin{tabular}{rrrrr}\toprule
$f$&Roots&Leaves&Two proposals&Three proposals\\\midrule
0&4&28581&10541&2712\\
1&1&3845&0&0\\
2&1&24335&0&0\\
3&1&3310&0&0\\
4&3&29892&4301&0\\
5&1&21437&0&0\\
6&1&12653&0&0\\
7&1&21203&0&0\\\midrule
Total&13&145256&14842&2712\\
\bottomrule\end{tabular}
\end{center}
There were $290499=2\cdot145256-13$ nodes, of maximum depth 52.
The subboxes exhaust the parameter domains.
\end{proof}

\subsection{An explicit four-edge obstruction}
Use the two vectors $(899405158,2750928628)$ and
$(1419058263,1555815634)$ in order, followed in reverse order by
their reflections in the horizontal axis. Divide by the sum $L$ of
the four lengths. The resulting path needs scale strictly greater
than $1.010426$ in $P$. Here is an integer test independent of the
preceding search. For each chirality $g=\pm1$ and each triple of rows
with positive cyclic cross products $\lambda_i=[n_{i+1},n_{i+2}]$
(indices local to an ordered triple), choose arbitrary unscaled path
vertices $(X_i,Y_i)$ independently, repetitions allowed. Form
\[
 Z=\frac{\sum_i\lambda_i(a_i X_i+g b_i Y_i,\ b_i X_i-g a_i Y_i)}
         {\sum_i\lambda_i h_i}.
\]
A placement at angle $\theta$ and scale $\rho$ implies
$Z\cdot(\cos\theta,\sin\theta)\le L\rho$ for every $Z$ by cancellation
of translation. The two rational hulls have 22 vertices each.
With $\widehat L$ obtained by rounding each length up to a multiple of
$10^{-14}$, each consecutive pair $U,V$ in positive hull order has
$[U,V]>0$ and $[U,V]^2>(1.010426\widehat L)^2|V-U|^2$
(\texttt{Attacks.cjs}). Thus both hulls contain the required disk
strictly. This rules out this shape at unit scale. It does not compare
the two optimal areas strictly.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.017cm,y=-0.017cm]
\filldraw[fill=sea!9,draw=sea,thick] (508.83,47.396)--(421.636,78.079)--(363.796,101.492)--(37.994,250.916)--(60.28,261.295)--(81.618,270.435)--(102.911,278.775)--(124.003,286.29)--(287.115,338.829)--(308.863,343.97)--(711.718,344.038)--cycle;
\draw[burnt,thin,densely dashed] (510.255,45.58)--(422.152,76.583)--(363.708,100.24)--(34.509,251.221)--(57.028,261.709)--(78.588,270.944)--(100.103,279.371)--(121.416,286.965)--(286.228,340.051)--(308.202,345.246)--(715.258,345.314)--cycle;
\draw[black!55,densely dotted] (508.83,47.396)--(363.796,101.492);
\fill[black!70] (421.636,78.079) circle (1.6pt)
node[above left,inner sep=1pt] {\small $V_1$};
\draw[burnt,very thick] (333.118,345.25)--(394.31,158.197)--(490.823,52.418)--(587.302,158.23)--(648.429,345.303);
\fill[burnt] (333.118,345.25) circle (1.7pt);
\fill[burnt] (394.31,158.197) circle (1.7pt);
\fill[burnt] (490.823,52.418) circle (1.7pt);
\fill[burnt] (587.302,158.23) circle (1.7pt);
\fill[burnt] (648.429,345.303) circle (1.7pt);
\end{tikzpicture}
\caption{The three-edge cover $P$ (solid outline), and an illustrative
placement of the four-edge path in an enlarged copy (dashed).
Removing $V_1$ and joining its neighbors gives the ten-vertex
body in Theorem~\ref{th:seven}. The scale test uses all angles.}
\end{figure}

\section{An obstruction to enlarging the three-edge cover}\label{sec:seven}
Let $I=\operatorname{conv}\{V_0,V_2,\ldots,V_{10}\}$, so that $|I|$
is about $0.24278658$. No directions of supporting lines of the enlarged
body are prescribed.
\begin{theorem}\label{th:seven}
There are seven paths with six edges and length at most one such that
any convex body $K$ containing congruent copies of them satisfies
\[
 I\subset K\ \Longrightarrow\ |K|>0.24371008,\qquad
 0.99994I\subset K\ \Longrightarrow\ |K|>0.24368490 .
\]
Here inclusion may be after any isometry, independent of the seven placements.
\end{theorem}
\subsection{Support estimates}
Use the paths
\[
 (-a,0),\ (-k,g),\ (-x,Y),\ (0,y),\ (x,Y),\ (k,g),\ (a,0).
\]
In the table the first column is the upper endpoint of a height interval
starting at the preceding endpoint, initially $0.43615$. Divide only
the other six columns by $10^{10}$.
\begin{center}\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{rrrrrrr}\toprule
Height&$a$&$k$&$g$&$x$&$Y$&$y$\\\midrule
0.43825&2255837506&1912655019&1403322705&1163843759&3127969792&4332764861\\
0.4401&2264088431&1926229232&1395502865&1197134217&3094242920&4323108038\\
0.4412&2268994270&1934298536&1390793901&1216468944&3074869187&4317326473\\
0.4419&2272116152&1939432748&1387774148&1228602607&3062792489&4313631730\\
0.4424&2274346056&1943099670&1385606088&1237190792&3054282846&4310985165\\
0.4428&2276129991&1946032906&1383865143&1244014867&3047543900&4308863433\\
0.44309&2277423309&1948159483&1382599012&1248937183&3042695474&4307322649\\
\bottomrule\end{tabular}
\end{center}
Rounding each edge length upward to a multiple of $10^{-10}$ gives
total at most $0.9999999904$. Write $h=h_K$. If the full vertical
height of $K$ is at most the listed endpoint, a copy of that path implies,
for $0.68419\le B\le0.68420$ and $2.4\le\sigma\le4.2$,
\begin{equation}\label{e:cap}
 h(1,B)+h(-1,\sigma-B)+\sigma h(0,-1)\ \ge\ L+\sigma y,\qquad
 L=x+0.68420(Y-y).
\end{equation}
We may round $L$ down to a multiple of $10^{-10}$. In all rows
$0.032<L<0.039$ and $0.430<y<0.434$.
The tested sum is translation invariant and the path is mirror symmetric.
Let $\theta_0=2\arctan(3/50)$, with cosine $2491/2509$ and sine
$300/2509$. For width it suffices to consider angles in $[0,\pi/2]$.
On $[\theta_0,\pi/2]$ the vertical width exceeds the listed endpoint.
This is checked at the endpoints and at hull edge normals other than
the base by squared cross products, as in Section~\ref{sec:poly}.
On the four remaining families $\pm\theta,\pi\pm\theta$, with
$0\le\theta\le\theta_0$, test respectively the right shoulder, peak and
lower endpoint, or the two endpoints and peak. Lower bounds are
\[
\begin{split}
 &[x+B(Y-y)+\sigma y]\cos\theta+
   [\sigma a\pm(y-Y+Bx)]\sin\theta,\\
 &(2a+\sigma y)\cos\theta\pm(2B-\sigma)a\sin\theta .
\end{split}
\]
Each is at least $x+B(Y-y)+\sigma y$ at both endpoints. Checking
the four corners of the $(B,\sigma)$ rectangle suffices by affinity
in each variable. Intermediate unit directions are nonnegative
combinations of the extreme directions with coefficient sum at least
one. This proves \eqref{e:cap}.

\subsection{Accounting for changes to all sides}
Suppose $sI\subset K$ with $s=1$ or $0.99994$. Use row 10 of $P$ as
the downward direction and put
\[
 \begin{gathered}
 m=|n_{10}|,\quad D=-[n_0,n_{10}],\quad
 B=-n_0\cdot n_{10}/D,\\
 z=\frac{m(sh_0-n_0\cdot X)}{D},\quad v=\frac{sh_{10}-n_{10}\cdot X}{m}.
 \end{gathered}
\]
This area-preserving change has $B$ in the specified interval. In
orthonormal coordinates $(X_1,X_2)$ with the positive first axis chosen
toward row 0, it is $(z,v)=(-X_1-BX_2,X_2)$ up to translation.
The sides at the origin of $sI$ run to $(0,r)$ and $(e,0)$.
The new chord runs from $(0,r)$ to $(c,G)$ and is the upper boundary on
$[0,c]$. Direct intersection gives, with $A_0=|sI|$,
\[
\begin{gathered}
 0.43615<r<0.43620,\quad e>0.5923,\quad 0.2677<c<0.2678,\\
 0.35655<G<0.35660,\qquad A_0>0.24275.
\end{gathered}
\]
Let $-a_0$ and $-b_0$ be the minima of $z$ and $v$ on $K$.
The two triangles on the axial sides going to the corresponding
extreme points contribute at least $(ra_0+eb_0)/2$. In the negative
quadrant they are on opposite sides of $v=(b_0/a_0)z$ when both depths
are positive. They are disjoint in area from the upper cap.

Let $H\le0.44309$ be the total height. Write $f$ for the concave upper
boundary, $G'=f(c)\ge G$. If $G'\ge G+0.008$, a single chord gives
$|K|\ge A_0+0.004c>0.2438$. Otherwise $G'<0.36460$.
Take $(t,p)$ highest on $z\ge0$. Then $0\le t<c$, $p\ge r$ and
\[
 H-b_0-0.35a_0\le p\le H-b_0 .
\]
For a higher point at negative $z$, join it to $(c,G')$ and evaluate
at zero, using $(H-G)/c<0.35$.

If $t<L$ take $\sigma=(c-t)/(p-G')\in(2.4,4.2)$.
By \eqref{e:cap},
$\max_K(z+\sigma v)\ge L-a_0+\sigma(y-b_0)$.
Outside $[t,c]$ the upper boundary lies below the extended chord
between $(t,p)$ and $(c,G')$ by concavity. Consequently the area
above that chord is at least
\[
 \frac{c-t}{2\sigma}[L-a_0+\sigma(y-b_0)-t-\sigma p]_+ .
\]
Indeed, join a point witnessing the excess to both ends of the chord.
Add the chords on $[0,t]$ and $[t,c]$, subtract the old chord, and
add the axial triangles. Dropping the positive part gives
\begin{align*}
 2(|K|-A_0)\ \ge\ &
 r a_0+e b_0+c(G'-G+y-b_0-r)\\
 &+(p-G')(L-a_0)+t(r-y+b_0).
\end{align*}
If $t\ge L$, the two chords alone give the same bound by
$2\int_0^c f\ge c(G'+p)+t(f(0)-G')$, since $p\ge r>y$.
Use $c>L$, $p-G'<0.09$ and the lower estimate for $p$.
The coefficients left on $a_0,b_0$ are at least $r-0.09-0.35L$ and
$e-c-L$, both positive. We obtain
\[
 2(|K|-A_0)\ge c(y-r)+(H-G)L .
\]
Substitute the lower endpoint of the applicable interval for $H$.
If $H>0.44309$ take a Minkowski convex combination of $sI$ and $K$
of height exactly $0.44309$. It remains between them. For this body
the axial triangles and the chord estimate with $p$ give
$2(|K|-A_0)\ge c(0.44309-r)$ without needing any path in the intermediate
body. Indeed the estimate before substitution is $ra_0+eb_0+c(p-r)$
unless $G'\ge G+0.008$, which was already sufficient.
The integer computations in \texttt{SevenCaps.cjs} use
$10^{14}-1<m<10^{14}+1$ and outward rounding. The least lower bounds
over the seven rows and the high case are $0.2437100865$ and
$0.2436849103$ respectively. This proves Theorem~\ref{th:seven}.
\hfill$\square$

\section{A fifteen-sided cover and its transfer tests}\label{sec:upper}
We describe the computation in two stages, so the
geometric argument and the individual finite checks can be audited
separately. We use the shortest path method of Keller~\cite{Keller},
as developed by Correia~\cite{Correia} and Choi~\cite{Choi}.
Only the starting cover is taken from Choi's theorem.

\subsection{The half-planes}
In this section take $s_i(x)=h_i-n_i\cdot x$ from the following table
with all entries except indices divided by $10^{10}$. These are the
rows of \cite[Table 2]{Choi}.
\begin{center}\small
\begin{tabular}{rrrr}\toprule
$i$&$10^{10} n_{ix}$&$10^{10} n_{iy}$&$10^{10}h_i$\\\midrule
0&8105253091&5857036138&10099719019\\
1&-3777221168&9259190043&594530123\\
2&-4191334247&9079246512&220298634\\
3&-4450421600&8955096179&0\\
4&-3997717587&-9166147178&-2167344040\\
5&-3421530218&-9396442463&-2009845846\\
6&-2837818210&-9588888768&-1807431469\\
7&-1748798451&-9845897825&-1131596229\\
8&0&-10000000000&0\\
\bottomrule\end{tabular}
\end{center}
Write $N=\bigcap_{i=0}^8\{s_i\ge0\}$ and define two more slacks by
\[
 s_{j+5}=0.505s_j+0.495s_{j+1}-0.000491,\qquad j=4,5.
\]
Put $D_0=N\cap\{s_9,s_{10}\ge0\}$. Recursively intersect $D_{m-1}$
with $(s_a+s_b)/2\ge q$ as follows. The right column rounds areas upward.
\begin{center}
\begin{tabular}{crrrl}\toprule
$m$&$a$&$b$&$q$&Area of $D_m$ below\\\midrule
0&--&--&--&0.24368196439271144\\
1&4&9&0.00015&0.24368049860731839\\
2&9&5&0.00015&0.24367906184737866\\
3&5&10&0.00014&0.24367777276473907\\
4&10&6&0.00014&0.24367650920848837\\
\bottomrule\end{tabular}
\end{center}
Consecutive intersections satisfy every half-plane and all edges are
nondegenerate. In coordinates $(s_a,s_b)$ each new removed triangle
has legs $2q$, so the saving is $2q^2/[n_a,n_b]$. Enumerating all
feasible pairwise intersections and taking their rational hull gives
independently
\[
 \lfloor 10^{35}|D_4|\rfloor=24367650920848836560515946572895592 .
\]
We describe exactly the certificate implications used for
$N\Rightarrow D_0\Rightarrow D_1\Rightarrow D_2\Rightarrow D_3
\Rightarrow D_4$, where an arrow transfers all paths of length at most
one that fit the source.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.017cm,y=-0.017cm]
\fill[sea!9] (44,17)--(740,17)--(739.92,103.17)--(627.29,171.25)--(557.03,202.47)--(503.82,217.52)--(432.86,226.22)--(384.87,224.35)--(311.88,209.22)--(265.24,191.59)--(191.69,151.35)--(43.88,45.15)--cycle;
\draw[burnt,dashed] (43.88,45.15)--(228.24,177.61)--(348.15,222.92)--(468.16,227.6)--(591.98,192.59)--(739.92,103.17);
\filldraw[fill=burnt!70,draw=burnt] (191.69,151.35)--(265.24,191.59)--(228.24,177.61)--cycle;
\draw[burnt!75,thin] (228.24,180.61)--(228.24,260) node[below,black] {\small $4,9$};
\filldraw[fill=burnt!70,draw=burnt] (311.88,209.22)--(384.87,224.35)--(348.15,222.92)--cycle;
\draw[burnt!75,thin] (348.15,225.92)--(348.15,260) node[below,black] {\small $9,5$};
\filldraw[fill=burnt!70,draw=burnt] (432.86,226.22)--(503.82,217.52)--(468.16,227.6)--cycle;
\draw[burnt!75,thin] (468.16,230.6)--(468.16,260) node[below,black] {\small $5,10$};
\filldraw[fill=burnt!70,draw=burnt] (557.03,202.47)--(627.29,171.25)--(591.98,192.59)--cycle;
\draw[burnt!75,thin] (591.98,195.59)--(591.98,260) node[below,black] {\small $10,6$};
\draw[sea,very thick] (43.88,45.15)--(191.69,151.35)--(265.24,191.59)--(311.88,209.22)--(384.87,224.35)--(432.86,226.22)--(503.82,217.52)--(557.03,202.47)--(627.29,171.25)--(739.92,103.17);
\node[sea] at (395,57) {\small retained region};
\end{tikzpicture}
\caption{The four successive cuts along the lower boundary of $D_0$.
The labels are pairs of original row indices. The plot uses $x$ and
$y+0.36x$, with the vertical scale magnified by a further factor of
approximately $9.4$. The shaded triangles are removed.}
\end{figure}

\subsection{What a leaf has to prove}\label{sec:leaf}
For a failed transfer, take nested finite samples along a counterexample
with mesh tending to zero. Their convex hulls fit the source. If all fit
the target, compactness of orthogonal maps and bounded translations give
a placement of the entire path in the closed target. Thus some finite
hull $Q$ fails. Each target has a chord longer than one, so $Q$ has
interior. A shortest open path through its vertices has length at most
one by comparison with first visits along the original path. It has no
crossing edges by reversal of the intermediate subpath. Every prefix
therefore forms a circular interval of hull vertices. Otherwise two
pairs of alternating vertices, one pair in the prefix and one in the
suffix, would be joined by disjoint paths in the convex polygon.

In each tested support direction take the counterclockwise last endpoint
of the exposed face. These choices advance in circular order as the
normal turns. Distinct labels may occupy one vertex. Sort tied directions
by label number. One may first label all directions needed on a full
branch. On visiting a vertex, expand its block starting at the end
adjacent to the already visited block, choosing an end arbitrarily for
the first and last blocks. This costs no length. Restriction to fewer
labels preserves prefix continuity and relative order. Equivalently,
fix the endpoint choice at each visited vertex on the original hull
before labels are introduced. Thus subsequent tests can use the same
visit order, even at ties.

Let $p_l$ be the labeled points measured relative to a point labeled
zero, so $p_0=0$. After nonnegative combination and elimination of
auxiliary variables a leaf gives
$\sum f_l\cdot p_l\ge B>0$. Redefine $f_0=-\sum_{l>0} f_l$.
If $\pi$ is a possible visit order, summation by parts gives
\[
 \sum_l f_l\cdot p_l
 =\sum_{j=1}^{r-1}
  \left(\sum_{i=1}^j f_{\pi_i}\right)\cdot(p_{\pi_j}-p_{\pi_{j+1}})
 \ \le\ \max_{j<r}\left|\sum_{i=1}^j f_{\pi_i}\right|.
\]
It suffices to check that the squared norm of each possible prefix
force is strictly below $B^2$. A prefix containing zero can be replaced
by its complement. For an interval to occur it must be growable from
a singleton by adjoining either end, and its complement must be
growable in reverse order. Precedence constraints are imposed at every
step. For a prescribed middle label among three, a prefix can contain
neither that label alone among the three nor precisely the other two.
This interval recursion only needs to retain a superset of the possible
prefixes.

For a test polygon $G=\{d_i\cdot x\le g_i\}$ without parallel sides,
the fixed-orientation minimum scale after translation is
\begin{equation}\label{e:trip}
 \max_T\Phi_T(M),\qquad
 \Phi_T(M)=\sum_{i\in T}\lambda_{T,i}h_{Q-C}(M^{\mathsf T}d_i),
 \qquad \lambda_{T,i}=\frac{w_i}{\sum_{j\in T}w_jg_j}.
\end{equation}
Here $C$ is any origin, $T$ ranges over positive triples, and the
$w_i$ are the cyclic determinants of the two other normals with signs
chosen all positive. This is the dual in Section~\ref{sec:poly} after
grouping equal normals. The sum of offsets is positive by testing an
interior point. At a test angle branch over all possible maximizing
triples. Label the three support points. The winning expression
dominates each competitor. For a competitor changing one row, retain
the shared support points and use any known point for the remaining
support, which only weakens the comparison. Additionally, labels can
be compared in each other's support directions.
All test matrices are rational orthogonal maps:
\[
 M^{\mathsf T}(x,y)=(cx+sy,g(cy-sx)),\qquad
 (c,s)=\frac{(b^2-a^2,2ab)}{b^2+a^2},\quad g=\pm1 .
\]

\subsection{The two simultaneous initial cuts}
Use the original lines of $N$ with normals $r_i=10^{10} n_i$ and
offsets $c_i=10^{10}h_i$. Let $V_i$ be their successive intersections.
Choose \emph{one} minimum-scale placement
$Q\subset(1-\rho)z+\rho N$, where $z=V_0$ and $0<\rho\le1$.
At least one new line at $j=4,5$ is violated in this placement.
For that $j$ use $\omega_j=1.01,\omega_{j+1}=0.99$,
$(a,h)=\sum_{i=j}^{j+1}\omega_i(r_i,c_i)$, $q=9820000$.
Let $C$ support $Q$ in direction $a$, $d=h-a\cdot z>q$ and
$\ell_i=\omega_i(\rho c_i+(1-\rho)r_i\cdot z-r_i\cdot C)$.
All three quantities $1-\rho,\ell_j,\ell_{j+1}$ are nonnegative and
\[
 d(1-\rho)+\ell_j+\ell_{j+1}=h-a\cdot C<q .
\]
Consequently the right side $C_0+R\rho+U\ell_j+V\ell_{j+1}$ of a
combined inequality has lower bound
$C_0+R-q\max(0,R/d,-U,-V)$. Taking this bound after combination keeps
the same three slack variables throughout the test.
For $r_i=\alpha_i r_j+\beta_i r_{j+1}$ one has
\[
 -r_i\cdot p_l\ge \rho(r_i\cdot V_j-c_i)
       -\alpha_i\ell_j/\omega_j-\beta_i\ell_{j+1}/\omega_{j+1}.
\]
Every test of $N$ has a maximizing triple among 15 with
$\Phi_T\ge\rho$. For an initial rotation with $c>0$ and $s\ne0$
use also
\[
 -\operatorname{sgn}(s)\sum_{i\in T}\lambda_{T,i}(Jr_i)\cdot p_{l_i}
 \ge \rho(1-c)/|s|.
\]
Indeed the unrotated sum for these same labels is at most $\rho$.
Every test of $D_0$ has at least one of 21 triples exceeding one.
For the two extra rows the stored normalization uses offsets
$101c_j+99c_{j+1}-800000000$ and normals $101r_j+99r_{j+1}$.
The actual offset is smaller by $182000000$, so the right side with
the stored weights is $1-182000000(\lambda_9+\lambda_{10})$.
One can weaken the strict comparison to a weak one. Further branches
choose the middle of three labels or subdivide $p_{l,x}+V_{j,x}$
by closed intervals of a hundredth-unit grid with exterior tails.
The check uses the interval argument of Section~\ref{sec:leaf}.
Scaling rows by $10^{32}$, round the right coefficients down in the
nonnegative basis $(1,\rho,\ell_j,\ell_{j+1})$ and subtract two
units per vector rounded to integer coordinates because $|p_l|\le1$.
An independent implementation uses $10^{38}$ and tests the four
simplex vertices. The respective trees for violations at rows 4 and
5 contain 231157 and 259212 leaves.

\subsection{Four further cuts, retaining the previous faces}
At each stage $m$ call the incoming row 11, and relabel earlier new rows
12, 13 and 14 in order. In a hypothetical failure increase the threshold
in $(s_a+s_b)/2\ge t$ from zero to $q$. Let $t_*<q$ be the last feasible
value and fix a placement there. A point $C$ supports the incoming face:
otherwise one could increase $t$ slightly. It lies in the triangle
formed by the old corner and the two new endpoints at $q$, since
$s_a(C),s_b(C)\ge0$ and $s_a(C)+s_b(C)=2t_*$. Use barycentric parameters
$v,w\ge0$, $v+w\le1$ relative to that corner.

At $t_*$ no orientation puts $Q$ in the interior by translation.
Translate the test container to have the origin inside it for computing
scales. The current angle minimizes the maximum in \eqref{e:trip}.
The left derivative of a finite maximum of smooth functions is the
minimum derivative among active terms. Choosing the counterclockwise
last supporting vertex realizes the left derivative of each support
term. The positive triples, by direct determinants, are $(0,i,j)$,
$1\le i\le3$, and $j$ any lower face. Some such triple has contacts
$B,D,A$ on rows $0,i,j$ with
\begin{equation}\label{e:torque}
 [n_i,n_j][B,n_0]+[n_j,n_0][D,n_i]+[n_0,n_i][A,n_j]\le0 .
\end{equation}
Indeed each gap in an active positive combination is zero, and its
denominator is positive. Translation cancels from this derivative.
At $t_*=0$ the incoming inequality may be redundant, but the same
finite maximum and left derivative still apply.

The following table lists the $j$ excluded by strict positivity in
\eqref{e:torque} and the remaining cases, keeping a redundant check
of 9 in stage 1. For each excluded row use both endpoints of the old
edges for $B,D,A$, except that row 11 uses all three corners of the
triangle for $A$. Multiaffinity makes these tests sufficient.
\begin{center}\small
\begin{tabular}{crrrr}\toprule
Stage&Excluded&Before 11&At 11&After 11\\\midrule
1&4,9,11&--&--&9,5,10,6,7,8\\
2&4,12,9,11&--&--&5,10,6,7,8\\
3&4,12,9,13&5&11&10,6,7,8\\
4&4,12,9,13&5,14,10&11&6,7,8\\\bottomrule
\end{tabular}
\end{center}
For $j$ after row 11 the circular order is $A,B,D,C$. The possible
visits up to reversal are
\[
 ABCD,\ ABDC,\ ACBD,\ ACDB,\ BACD,\ BADC,\ BDAC,\ CABD.
\]
For $j$ before row 11 apply the substitution
$(A,B,C,D)\mapsto(A,C,D,B)$, giving circular order $A,C,B,D$.
If $j=11$, one has $A=C$ by the common endpoint convention, with
labels $C,A$ in that tie order. The original list then suffices.
Use $n_{11}\cdot(A-C)=0$ in place of a contact equality at the
\emph{final} threshold. Thus no argument requires $t_*=q$.

\paragraph{Fixed tests.}
Reserve $(i,j,\mathrm{order})=(3,8,ABCD)$ for a separate rotation
argument. All other roots use tests of the final polygon or of
explicit polygons inside it. To specify the latter write $W_i$ for
the intersection of row $i$ with its successor in final boundary order.
Add directed chords retaining the left half-plane, in order
\[
\begin{array}{c|rrrrrrrr}
 &B_1&B_2&L_1&L_2&L_3&L_4&L_5&L_6\\\hline
(i,j)&(0,3)&(0,2)&(3,7)&(4,7)&(3,8)&(3,6)&(10,7)&(3,10)
\end{array}
\]
where $(i,j)$ means $W_i W_j$. In every test retain row 0. Write
$I'=(1,2,3)$ and $J'=(4,\ldots,10+m)$ in numerical enumeration order.
The two further lists select one index each for every positive triple.
The table uses numerical order only for enumeration. The checkers use
geometric order for intersections and verify containment by the vertices.
\begin{center}\small
\begin{tabular}{cll@{\qquad}cll}\toprule
Test&Upper&Lower&Test&Upper&Lower\\\midrule
0&$I'$&$J'$&6&$B_2,3$&$4,L_2,8$\\
1&$B_1$&$L_1,8$&7&$B_1$&$L_6,L_5,8$\\
2&$B_2,3$&$L_1,8$&8&$B_2,3$&$L_6,L_5,8$\\
3&$I'$&$L_1,8$&9&$I'$&$L_6,L_5,8$\\
4&$B_1$&$L_3$&10&$B_1$&$J'$\\
5&$B_1$&$4,L_2,8$&11&$B_2,3$&$J'$\\\bottomrule
\end{tabular}
\end{center}
At every test a maximizing triple must reach at least one. Use the
constraints of Section~\ref{sec:leaf}, all the old inequalities on
$C+p_l$, the contact equalities and \eqref{e:torque}.
Binary order branches may decide which of two labels is visited first.
A leaf may discard tests and labels, retaining only necessary inequalities.
If a combined inequality is
$\sum f_l\cdot p_l+uv+tw\ge H$, take $B=H-\max(0,u,t)$.
Rows are scaled by $10^{36}$ and vector coefficients rounded down,
with a two-unit loss per vector. Right constants are rounded down,
and coefficients of $v,w$ on the left up. All resulting comparisons
are by integer products.

\paragraph{A continuous sweep for the last root.}
Here the old contacts $B,D,A$ lie on rows $0,3,8$. Set
$a=n_0$, $b=n_3$, $e=n_8$, $s=-b_x/a_x$, $k=b_y+sa_y$, $H=sh_0$.
Let $M(t)$ be rotation by $\pi+2\arctan t$ and put
\[
 U(t)=\frac{k h_Q(M(t)^{\mathsf T}e)+
 s h_Q(M(t)^{\mathsf T}a)+h_Q(M(t)^{\mathsf T}b)}H .
\]
This does not depend on translation. At the left endpoint the checks
exclude $U\le1$, testing all substitutions from the old four labels.
At the right endpoint they exclude $U\ge1$ using new support labels
$A',B',D'$ on rows $8,0,3$. By continuity $U=1$ somewhere.
At such a value translate so $B',D'$ touch rows $0,3$. Row 8 then
touches as well. For each remaining row $j$, write $n_j=xa+yb$.
For support point $X$ its excess is
\[
 n_j\cdot M X-x a\cdot M B'-y b\cdot M D'-(h_j-xh_0-yh_3).
\]
Exclude nonnegative excess for each $j$ at $U=1$. This uses all old
inequalities and the old contact inequality
$n_{11}\cdot C\ge h_{11}$, with $h_{11}$ the final offset.
Old and new labels are separate. Check their direction order on each
interval, then enumerate all compatible prefix orders.
After the same summation by parts, a combined right side $W>0$ and
prefix vector $u+M(t)^{\mathsf T}v$ require strict positivity of
\[
 (W^2-|u|^2-|v|^2)(1+t^2)+2(u\cdot v)(1-t^2)+4t[u,v].
\]
For an interval $[l,r]$ substitute $t^2=xy$, $t=(x+y)/2$ and test
$(l,l),(l,r),(r,r)$. These are the degree-two Bernstein coefficients.
The same rule tests direction signs. This proves the whole sweep
without inferring coverage between sampled angles.

\begin{center}\small
\begin{tabular}{crrrr}\toprule
Stage&Fixed leaves&Left endpoint&Right endpoint&Sweep pieces\\\midrule
1&44742&$-0.02$&0.05&1611\\
2&6982&$-0.06$&0.05&2800\\
3&3204&$-0.087$&0.05&3304\\
4&3559&$-0.10$&0.05&4587\\\midrule
Total&58487&&&12302\\\bottomrule
\end{tabular}
\end{center}
Each failed transfer would supply a branch ending in a contradiction
or would give the reserved case just treated. Thus subject to the
finite certificates specified above the four transfers hold. With
the initial two-cut computation and \cite[Theorem 1.1]{Choi}, they
give $\alpha\le|D_4|<0.24367650920848837$. The independent exact area
calculation alone would not establish this covering property.

\section{A lower-bound transfer using two vertices}\label{sec:lower}
The gain here is much smaller than the gain on the covering side.
The useful point is a way of obtaining simultaneous area losses
when some of the vertices come from copies that must stay rigid.

\subsection{Finite inputs and the precise implication}
Use the unit segment $L$, two adjacent sides $T$ of an equilateral
triangle of side $1/2$, and the 46 paths in Appendix~\ref{app:wit}, each
normalized separately to length one. A row of the list gives $(a,b,c)$
in units of $2^{-44}$, with the following two templates:
\[
\begin{aligned}
 U&=((-a,c),(-b,-c),(b,-c),(a,c)),\\
 Z&=((-a,0),(-b,-c),(b,c),(a,0)).
\end{aligned}
\]
The table and the following inputs refer to these shapes only.
All decimals in comparisons are rational. Write
\[
\begin{gathered}
 A=0.24108,\quad H=0.2410800023517,\quad H_0=0.241080003,\\
 H'=0.24108000274,\quad D=1.102,\quad B=0.47697635,\\
 e=0.00518,\quad \varepsilon=6\cdot10^{-9},\quad
 s=9.98\cdot10^{-11},\quad\delta=3\cdot10^{-6},\\
 M=2^{48},\qquad T_0=\lceil 2MA\rceil/(2M),\qquad
 S(Q)=\sum_j [q_j,q_{j+1}]
\end{gathered}
\]
with cyclic indices. We state the inputs separately because checking
numerical margins for an existing tree is cheaper than reconstructing it.

\begin{enumerate}
\item For any cover of the 48 paths of area $h\le H_0$, the least
circumscribed quadrilateral area $O_4$ exceeds $0.2437$.
Each side of a diameter line reaches height more than $0.001217$.
For every single pair of copies of $L,T$,
$h-|\operatorname{conv}(L\cup T)|>0.000018$.
The finite tests used for these inputs are respectively the
quadrilateral, support and five-point gap tests.
\item Use the 29-root exclusion calculation for $L,T$ and the 25
unscaled paths labeled $U_0,C_0,F_{00},\ldots,F_{25}$, omitting
$F_{09},F_{10},F_{13}$. Each of those 25 paths has length at most
$1-s$. We need the following property of this calculation.
For a placement of the unscaled copies inside a cover of all 48
unit witnesses with area at most $H'$, the true parameters start
in a root box. At some deletion or terminal node there must be a
nonnegative combination of the affine cuts which is strictly positive
there. For a cut $\ell$ based on a $k$-point cycle $Q$ the bound is
\begin{equation}\label{e:cut}
 M\ell\le M(S(Q)-2T_0)-262144k+c_k,\qquad
 c_5=320,\quad c_k=200k\quad(k\ne5).
\end{equation}
Cycles with $k\ge6$ have the projection test described below.
Here the cover for the root and area estimates may be enlarged to
include the unscaled copies.
\end{enumerate}

\begin{proposition}\label{pr:lift}
Under these finite inputs the 48 witnesses force area strictly
greater than $0.2410800023517$. In particular the same lower
bound applies to $\alpha_3$ and $\alpha$.
\end{proposition}

For clarity we summarize how the tree input is used. Fix the segment
horizontally. Boxes specify translations and angles of the copies,
with two branches on introducing a $Z$ chirality. At an angular midpoint
the transformed point $v$ is replaced by
$v+\sin(\theta)Jv-(1-\cos(\theta))v$, with the centered angle ranging
over the box. Normalize sine to a variable in $[-1,1]$ and the cosine
deficit to one in $[0,1]$. All points of one path use the same
variables. Expanding the signed area, bound products of independently
bounded variables below by minus the absolute coefficient, or by its
minimum with zero for nonnegative products. Retain the affine terms
in the symmetric variables. Directed-rounding allowances give
\eqref{e:cut}. The five-point allowance uses an error at most $58/M$
per point before forming the cycle. Indeed
$5(58D+58^2/M)<320$. In the older computation the three large roots
were split into 272, 345 and 419 subtrees. The combined counts were
22428791 nodes and 6335387 terminal leaves. The present argument
requires the actual exclusion inequalities, not merely those counts.
In particular, the old bound $h>T_0$ by itself would be insufficient.

For at most five points in any order $S(Q)$ is at most twice the area
of their hull. To see this maximize successively in any nonextreme
point by moving it to an extreme point. A repeated point splits the
cycle and one part has at most two edges. For four or five points in
strictly convex position, slide one vertex parallel to the chord
between its hull neighbors while retaining the cyclic hull order.
Its permissible interval is bounded by the adjacent outer edges.
Area stays fixed and $S$ is affine, so an endpoint with a collinearity
can be used without loss. This reduces to the preceding cases.
For longer cycles the test requires at most two cyclic sign changes
in the nonzero edge projections along some direction. The cycle then
splits into two monotone chains. Integrating their height difference
along this direction gives $S(Q)\le2h$ in any containing body of area $h$.

\subsection{Matching nearly full pentagons}
Assume for contradiction $h=|K|\le H$. With $I_4$ the largest area
of an inscribed quadrilateral, the mixed area inequality (see
\cite{Chakerian}) gives $2I_4\le2h^2/O_4<B$.
Indeed for any inscribed quadrilateral $F$, let $P_F$ be circumscribed about $K$ with
sides parallel to those of $F$ and outward normals in the same order.
Then $V(F,K)=V(F,P_F)$ by the support sum formula. Monotonicity
and Minkowski's mixed area inequality give
$h^2\ge V(F,K)^2\ge |F|O_4$. A triangle follows by approximation.
The absolute determinant of any two chords is at most $2I_4$.
Hence the width perpendicular to any unit segment is below $B$,
and $d=\mathrm{diam}\,K\le4B/\sqrt3<D$ using $T$.

Call a five-point cycle large when $S\ge2A$.
All its points are extreme since $2A-B>e$. Deleting one loses
double area more than $e$. Each positively ordered triple has double
area greater than $e$: among its vertices two are adjacent on the
pentagon and the minimum height of the other three above that edge
is attained at a neighbor. In fact a large cycle has positive hull
order. Otherwise the hull double area minus the given cyclic sum
is nonnegative by the preceding area bound and
has some nonzero integer determinant coefficient. Move the associated
two points respectively horizontally and vertically by $10^{-4}$.
Choose signs to make the quadratic variation at most $-10^{-8}$,
then reverse both if necessary to make the linear variation nonpositive.
Hull order is unchanged since every triple changes by at most
$2D\,10^{-4}+10^{-8}<e$. Nonnegativity for the perturbed cycle forces
the original deficit to be at least $10^{-8}>\varepsilon$, impossible.

Every edge of a large pentagon cuts off an exterior triangle of double
area at most $\varepsilon$ with any point in $K$. Its length is
greater than $e/D$, so the excess distance is less than $2\cdot10^{-6}$.
Expand about the incenter of the copy of $T$ of inradius greater than
$0.144$. A factor $1+2\cdot10^{-6}/(0.144-2\cdot10^{-6})$ covers $K$.
In particular $K$ is within $0.00002$ of the pentagon.

Any two large cycles can be matched in cyclic order within $\delta$.
At a vertex $p$ with neighbors $a,z$, use coordinates
$p+\lambda(a-p)+\mu(z-p)$. Both coordinates are at least
$-\varepsilon/e$ on $K$. Some vertex of the second pentagon has
$\lambda+\mu<\sqrt{\varepsilon/e}$, else the missed corner has double
area greater than $\varepsilon$. Thus the initial matching distance is
at most $D(\sqrt{\varepsilon/e}+4\varepsilon/e)<0.0012$.
The disks are disjoint and cyclic order is preserved by the triple
area bound. If the current bound is $b$, apply the exterior triangle
estimate in both directions to corresponding edges. For the displacement
$v_i$ and either incident edge vector $E$ of the first polygon,
$|[E,v_i]|\le\varepsilon+b^2$. Solving the two equations gives
$|v_i|\le 2D(\varepsilon+b^2)/e$. Successive upper bounds are
$0.000616,0.000165,0.000015,0.000003$.

\subsection{A common choice of motions}
Place each of the 25 unscaled paths enlarged by $1/(1-s)$ in $K$,
using the unit witnesses. If $d\ge1/(1-s)$ do the same for the
segment along a diameter. Otherwise place a unit segment starting at
a diameter endpoint, and note $d<1+10^{-9}$. Leave $T$ unchanged.
Vertices of enlarged paths will be contracted. The other labels are
called anchors. Of all large cycles on these labels choose a reference.
If there is none just contract about any point of $K$ and use the
small-cycle estimate below.

Mark each position in the reference matching at which any large cycle
uses an anchor. No anchor can have two positions since $e/D>2\delta$.
At most four positions are marked. Otherwise choosing one such anchor
per position yields a cycle of points from $L,T$ with
$S\ge2A-5D\delta-5\delta^2>2h-0.000036$, contradicting the gap input.
Replace the marked vertices of the reference by representative anchors,
giving priority to the segment endpoints when both occur.
Call the resulting pentagon $P=(p_j)$. Its ordered triple areas doubled
exceed $e-3D\delta-3\delta^2>0.005$, $S(P)>0.48214$, and every
large cycle is within $2\delta$ position by position.

For $c\in P$ write
$d_j(c)=[p_j-c,p_{j+1}-p_{j-1}]$ and
$f_j(c)=[p_j-c,p_{j+1}-c]$. Then $d_j=f_{j-1}+f_j$ and
\begin{equation}\label{e:fan}
 \max_{c\in\{p_0,\ldots,p_4\}}\bigl(d_i(c)+d_j(c)\bigr)
 \ \ge\ S(P)\qquad (i\ne j).
\end{equation}
For adjacent positions choose $c$ at the common endpoint of the two
missed edges. For nonadjacent positions choose either endpoint of the
one missed edge. All missed fan areas vanish.

Contract all enlarged copies by $s$ toward this same center $c$.
In units of $s$ the nominal first-order loss of $S$ at a contracted
position is $d_j(c)$, and for an anchor with velocity $V$ it is
$-[V,p_{j+1}-p_{j-1}]$. With at most three marked positions use
\eqref{e:fan} on two unmarked ones. With four marked positions and
only one segment endpoint represented, no triangle anchor can occupy
that endpoint's position. Pair it with the unmarked position and
translate the whole segment by $s(c-p_j)$. Either source at $j$
now gives the same contribution.

In the remaining case both segment endpoints occur. They cannot
be adjacent: the entire body lies within $0.00002+\delta$ of $P$
and their line is a diameter line, contradicting the two-sided height
input. Reflect and relabel cyclically to write
\[
 O=(0,0),\quad C=(q,-k),\quad R=(1,0),\quad Z=(u,v),\quad F=(X,Y).
\]
Then $k,v,Y>0.005$ and $0<q,u,X<1$ by the diameter estimate. Set
$a=uY-vX>0$ and $b=v(1-X)-(1-u)Y>0$. Thus
$v(u-X)=(1-u)a+ub>0$ and $S(P)=k+v+a=k+Y+b$.
Take as base of $T$ a side closest to horizontal. Its vertical
difference $t$ is at most $1/4$ and the triangle spans
$(\sqrt{3}\sqrt{1/4-t^2}+t)/2<B$, whence $t<7/64$.
The base spans more than $0.487$ horizontally. The third vertex lies
horizontally between its ends and differs from both by more than $0.148$
horizontally and $0.367$ vertically.

\paragraph{The unmarked position is $C$.}
Both $Z,F$ belong to $T$. Its third vertex cannot occur in a large cycle.
Otherwise it is within $2\delta$ of $O$ or $R$, say $O$ after reflection.
Thus $|a-\sqrt3/8|\le2D\delta$ and $0.265<k+v<0.266$.
As $T$ has vertical span greater than $0.433$, we have
$\max(v,Y)>0.4329$. Therefore $k<0.045$ and $0.220<v<0.266$.
The third vertex and $Z$ then have vertical difference between
$0.219$ and $0.267$, impossible. Take $c=F$ and translate $T$ down by
$s$. At $C$ the contribution is $k+Y$. At $Z$ it is either $b$
or $1-X\ge b$. At $F$ it is either zero or $u>0$.
The total is at least $S(P)$.

\paragraph{The unmarked position is above the segment.}
Reflect if necessary to make it $F$. Then $C,Z$ are vertices of $T$.
Call the third one $W$. At an endpoint position $j$ which cannot
use a triangle anchor, suppose that the horizontal coordinates of
its neighbors differ by at least $0.14$. Choose $c$ from
\eqref{e:fan} for $F,j$, and rotate the segment about its other endpoint
by $\pm3.5s$ with the favorable sign. If the endpoint occurs at $j$,
its contribution alone is at least $3.5\cdot0.14>2h$.
If a contracted label occurs there, use \eqref{e:fan} directly.

Apply this at $R$ if $W$ cannot occur there, since $|q-u|>0.148$.
Otherwise $|W-R|\le2\delta$ and $W$ cannot occur at $O$.
Use $O$ if $|q-X|\ge0.14$. In the remaining case $W$ must be the
right base point because all abscissae are at most $1+10^{-9}$.
If $C$ were the third point then $q>u+0.148>X+0.148$, impossible.
Thus $C$ is the left base point and $Z$ the third vertex. It follows
that $q\ge1/2-2\delta$, $X>0.359$, $v>0.366$ and $Y>vX/u>0.13$.
Choose $c=C$ and translate the triangle left by $2s$.
Writing $J_*=[R-C,Z-C]$, we have
$J_*\le\sqrt3/8+2D\delta<0.217$ and $d_F(C)=S(P)-J_*$.
The contribution at $Z$ is $2Y>J_*$ or $d_Z(C)\ge J_*$.
A triangle anchor at $C$ contributes zero and at $R$ contributes
$2(k+v)>0$. This completes the common choice.

\subsection{Error budget and conclusion}
For any large cycle the first-order error per contracted vertex is
at most $6D\delta$ by bilinear expansion. For an anchor it is at most
$14\delta$ by the bound $3.5$ on speed. The total is below $70\delta$,
and $S(P)-70\delta>0.4819$. Each displacement is at most $3.5s$
and its remainder after the linear term at most $7s^2$. Hence for
the moved cycle $Q'$,
\[
\begin{aligned}
 S(Q')&\le 2h-0.4819s+101s^2&&\text{for large cycles},\\
 S(Q')&<2A+17.5Ds+62s^2&&\text{for the other five-point cycles}.
\end{aligned}
\]
Here $5\cdot7D+5(3.5)^2<101$. Only one rigid copy was moved by
translation or by rotation of a segment about one endpoint.
The convex hull $K'$ of $K$ and the moved copies lies in a Minkowski
sum of $K$ with a segment of length at most $3.5s$. Thus
$|K'|\le h+3.5Ds<H'<H_0$. It still contains the original unit
witnesses. Use the moved segment to reset coordinates and follow
one set of actual parameters through the old tree. The five-point
bounds apply in every order, including after reflection.

For $k\le4$ we have $S\le B$ by the quadrilateral estimate applied
to $K'$. For $k\ge6$ the projection condition gives $S\le2|K'|$.
For the remaining cuts apply the two estimates just proved. Direct
rational comparison gives
\[
\begin{aligned}
 2M(H'-T_0)&<6(262144-200),\\
 M(2H-2T_0-0.4819s+101s^2)&<5\cdot262144-320,\\
 M(17.5Ds+62s^2)&<5\cdot262144-320 .
\end{aligned}
\]
Every cut in \eqref{e:cut} is strictly negative at the true parameters,
contradicting the positive combination in the tree input. A minimum
for the finite family is attained by fixing the segment, bounding the
translations using the triangle width, and taking the convex hull of
the placed paths. This proves Proposition~\ref{pr:lift}.\hfill$\square$

\section{Height and diameter tests without a prescribed inner polygon}
The containment assumptions on $I$ in Theorem~\ref{th:seven} are
substantial. Two related estimates require just a diameter or a
projection. We describe the continuous tests and give their finite
parameters. These checks are independent of the large transfer trees.

\subsection{A bound using only three-edge paths}
\begin{proposition}\label{pr:diam}
For a cover of all paths with at most three edges, of diameter $d$,
\[
 \begin{aligned}
 d\ge1.054&\ \Longrightarrow\ |K|>0.241100+0.118(d-1.054),\\
 d\ge1.067&\ \Longrightarrow\ |K|>0.243682+0.118(d-1.067).
 \end{aligned}
\]
\end{proposition}
\begin{proof}
Use units of $1/R$, $R=65536$. Take $(-16382,0),(0,28375),(16382,0)$
and the five paths of type $U$ from Section~\ref{sec:lower} with triples
\[
\begin{gathered}
 (15697,7864,11819),\ (15367,10569,10835),\ (15400,7191,12110),\\
 (15334,6160,12487),\ (15072,12039,7536).
\end{gathered}
\]
The six paths have length at most one and diameter at most $0.516$.
The triangle forces every directional width to be at least $28374/R$,
as is checked by its three altitudes.

Normalize diameter endpoints to $(0,0),(d,0)$ and vertical extremes to
$(x,h),(y,-b)$ with $0\le b\le h$, $0\le x\le d/2$, $0\le y\le d$.
Put $w=h+b$. For any rotated witness $V$ that fits up to translation,
mixed area with this inscribed quadrilateral gives
\begin{equation}\label{e:height}
 F_V=\sum_{n\in\{(-h,x),(h,d-x),(-b,-y),(b,y-d)\}} h_V(n)
 \le2|K|.
\end{equation}
The normals are counted with multiplicities and sum to zero. Indeed
if $Q$ is the quadrilateral then the sum is $2V_{\rm mix}(Q,V)$.
Inclusion of both placed hulls in $K$ proves the estimate by monotonicity.
Degeneracies follow by a limit.

For either asserted pair $(D_0,A_0)$ let $d_0=\lfloor RD_0\rfloor/R$.
Use the eleven height layers with endpoints, in the same integer units,
\[
 \begin{gathered}
 28374,28410,28450,28515,28581,28646,\\
 28712,28777,28967,29164,29623,30147.
 \end{gathered}
\]
Above the table $2|K|\ge dw$ suffices. On $[w_0,w_1]$ multiply both
$h,b$ by $w_0/w$. This cannot increase the support sum: the sum of
its first two terms is convex in $h$ and attains a minimum at zero by
testing a highest point in both terms. Use a lowest point for the
other two. With the reduced heights held fixed replace
$(d,x,y)$ by $(t,tx/d,ty/d)$. The resulting function $f(t)$ is convex
and $f(0)\le0.516w_0$. Consequently $f(d_0)>2A_0$ implies
$f(d)>2A_0+0.236(d-D_0)$, since
$2A_0-0.516(29623/R)>0.236D_0$.

It remains to cover the three intervals $[0,w_0/2]$, $[0,d_0/2]$,
$[0,d_0]$ for reduced $b,x,y$, respectively. For each box a single
witness suffices if at every angle its vertical span exceeds $w_1$
or its reduced sum exceeds $2A_0$. A lower test for that sum at four
chosen rotated vertices $(X_i,Y_i),\ldots,(X_l,Y_l)$ is
\[
 \begin{split}
 w_0(X_j-X_i)+d_0(Y_j-Y_l)
 &+b(X_i-X_j-X_k+X_l)\\
 &+x(Y_i-Y_j)+y(Y_l-Y_k).
 \end{split}
\]
It is affine in the parameters, so use the minimizing corner for each
endpoint angle. In each quadrant normalize $(N-t,t)$, $N=2^{17}$,
and bisect integer intervals. At both ends use the same four vertices
or the same ordered pair for a vertical-span test. The endpoint bound
extends to the interval by the positive combination argument in
Section~\ref{sec:seven}. All witnesses are mirror symmetric.
In \texttt{Short19.cjs} the two tests use respectively 11717 and 16729
geometric nodes, of which 5864 and 8370 are leaves. A rejected proposal
triggers another choice or subdivision and never discards an unproved box.
\end{proof}

\subsection{A diameter cannot be a boundary edge at small area}
Suppose the projection of $K$ on a supporting line has length $d\ge1$
and the whole projected segment belongs to $K$. For a universal cover
the next finite test gives
\begin{equation}\label{e:base}
 |K|>A+J_0(d-1),\qquad A=0.243730,\quad J_0=0.020.
\end{equation}
Besides $T$ and the twelve-edge witness of Section~\ref{sec:poly},
use the four $U$ rows below in units of $1/S$ with $S=2^{44}$.
\begin{center}\small
\begin{tabular}{lrrr}\toprule
&$a$&$b$&$c$\\\midrule
U0&3697444692768&2932031007109&2906947075387\\
F08&4030013742990&2990671627252&2855813611270\\
B7&3422859190806&2932031006039&2921742246359\\
B12&3364528208590&2932030969667&2924045566013\\\bottomrule
\end{tabular}
\end{center}
Include two paths $(0,0),(e,h),(L,0),(L+e,h)$. Their parameters are
\[
\begin{aligned}
 (L,e,h)&=10^{-9}(695435558,90017472,163305227),\\
 (L,e,h)&=10^{-9}(839119300,51602485,89929196).
\end{aligned}
\]
Before use, round $L,h$ down and $e$ up to multiples of $1/S$.
All lengths are at most one by direct squaring of the two-radical length inequality.

If \eqref{e:base} fails, take the support segment as $[0,d]$ at height
zero. The full height $w$ satisfies
$0.4388845\le w\le2(A+J_0(d-1))/d\le0.48746$, hence $d<2$.
The horizontal sections $[l(y),d-r(y)]$ are nested, with convex,
nondecreasing $l,r$ vanishing at zero. In $T$ take the side nearest
horizontal as base. Its height difference $q$ is less than $0.15$ since
$(\sqrt{3}\sqrt{1/4-q^2}+q)/2\le w$ and $q\le1/4$. If the third point
is below both base points then both base points are above $0.338$
and span more than $0.476$ horizontally. By nesting and convexity,
$2|K|\ge0.338(d+0.476)>2(A+J_0(d-1))$, impossible.
Thus the third point is above the base, at height at least $0.4330127$.
Its horizontal distances to the two lower points, on opposite sides,
are at least $C$ if $C\le\sqrt{1/4-w_1^2}$ for the layer ceiling $w_1$.
It follows that $l(0.4330127),r(0.4330127)\le d-C$.

Use successive layer ceilings $0.442,0.445,0.450,0.456,0.487460$
and corresponding $C=0.230,0.224,0.217,0.200,0.109$.
Test both zigzags and respectively B12, B7, U0, U0, F08.
At a fixed angle let $y_i$ be heights relative to the lowest vertex
and $x_i$ abscissae. For $0\le u\le y_i$, $0\le v\le y_j$,
$0\le c\le x_j-x_i$ one has $l(u)+r(v)\le d-c$.
Set $H$ to the maximum of the layer floor and all certified lower
heights. If $H>w_1$ the box is excluded. Otherwise use these rows,
the two triangle constraints, and $(H,H,0)$. Find $\mu_i\ge0$ with
\[
 \sum_i\mu_i(u_i-z)_+\ge(H-z)^2,\qquad
 \sum_i\mu_i(v_i-z)_+\ge(H-z)^2\quad(0\le z\le H).
\]
Checking zero, $H$ and the knots suffices by concavity of the differences
between knots. Interpolate $l,r$ at these heights from above by chords.
Each interpolant is a nonnegative combination of $(y-z)_+$ using
initial slope and slope increments. Integration yields
\[
 2|K|\ge da+\sum_i\mu_i c_i,\qquad a=2H-\sum_i\mu_i.
\]
The last test is $\min(a,2a-2J_0)+\sum\mu_i c_i>2A$ by $1\le d\le2$.

By symmetry of $U$ and a horizontal reflection of the whole problem,
it suffices to use half a turn for $U$. For each zigzag use both
chiralities with angle between $-\pi/4$ and $\pi/4$, since
$L/\sqrt2>2A$ and the hull is centrally symmetric. Use the preceding
quadrant parametrization with $N=2^{22}$. Split initially into half
quadrants. For height or horizontal differences use a common lower
bound at the two endpoints, rounded down to $10^{-9}$ and checked by
integer squares. Candidate dual weights are rounded up on this grid
and verified at all knots and in the last test. The checker
\texttt{Support19.cjs} reports 29460 nodes and 14890 leaves, including
3234 exclusions by height alone. This establishes \eqref{e:base}.

For any diameter of length $d\ge1$ let $b_\pm$ be the two heights
and $a_\pm$ the corresponding areas. Add the projection onto the
parallel supporting line on one side and take the hull. The added
area is $db_\pm-a_\pm$ because the projection is the diameter interval.
Since $a_\pm\ge db_\pm/2$, \eqref{e:base} gives
\[
 b_\pm>\frac{2(A-|K|+J_0(d-1))}{d}.
\]
Thus at area at most $0.24367650920848837$ each height exceeds
$0.00010698$, and Proposition~\ref{pr:diam} gives $d<1.067$.
At area at most $0.2411$ the corresponding bounds are $0.00526$
and $1.054$. These are necessary conditions, not an unconditional
area lower bound at either threshold.

\section*{Computational scope and disclosure}
The geometric arguments for Theorems~\ref{th:rigid} and~\ref{th:count}
do not use any of the covering computations. The three-edge proof
uses the Bernstein test in Section~\ref{sec:three} and can be run
independently of all the other trees. The witness calculations in
Theorem~\ref{th:seven} are finite checks of explicit small arrays.
The larger universal-cover argument uses the nonagon theorem of
Choi, the two initial trees, and the four transfer checks in order.
The last four were run separately, and all five areas after the
nonagon stage were recomputed by rational intersections.
The two initial trees were checked previously by two implementations.
For this paper their file hashes and the hashes of both programs
were compared with the sixteen recorded successful partitions.
This comparison does not independently verify the trees. We did
not rerun Choi's underlying computation.

Proposition~\ref{pr:lift} is deliberately stated as a transfer.
Its small rational comparisons do not reproduce the 29-root exclusion
or prove its auxiliary geometric inputs. Its use as a numerical
lower bound depends on those earlier computations.
The tree archive for that step uses regeneration from a finite plan
and a verifier, rather than distributing the original proof stream
of over ten billion bytes. The two numerical endpoints should be read
with these dependencies. No claim of priority is intended.

The author directed the project. OpenAI's ChatGPT generated the
mathematical arguments, the programs and the manuscript in multiple
sessions. The author reports no part of this manuscript as personally
checked and understood. Automated checks are not human verification.
This preprint has not been peer reviewed or formally verified.

\appendix
\section{Coordinates for the finite lower-bound family}\label{app:wit}
Add the unit segment and the equilateral two-edge path to the following
46 rows. Section~\ref{sec:lower} gives the step convention and the
normalization. The integer rows are given before scaling.
\begin{center}
\small
\begin{verbatim}
# Coordinates in units of 2^-44.  Name kind a b c
U0 U 3697444692768 2932031007109 2906947075387
C0 Z 7696581393662 6734508719455 1606570393813
F00 U 3422345270182 2550866976185 3092061364932
F01 U 5118222186890 2286984185545 2930554095040
F02 U 3462166283387 3061040371422 2860503753710
F03 U 4504740312297 3166593487678 2734073338223
F04 U 3960349477375 2286984185545 3145168772744
F05 U 3242058698117 2726788836612 3023696010533
F06 U 5924009045164 2199023255332 2722398315960
F07 U 4634046740870 2638827906399 2912516759527
F08 U 4030013742990 2990671627252 2855813611270
F11 U 5178611245679 3518437208531 2504868910978
F12 U 4213949438839 2111062325119 3172833953905
F14 U 3922370775583 2638827906399 3010997816277
F15 U 5144021255883 2990671627252 2695644771649
F16 Z 8087125018273 7679103676203 973480672407
F17 Z 7454052060787 6218167819334 1924288649518
F18 Z 7259923943097 5548277583163 2234520751384
F19 Z 7787228665294 7073025371532 1413061298823
F20 Z 8308354901901 8065412154864 660420197509
F21 Z 7159303570436 5092644667139 2399215557975
F22 Z 7932165310551 7380022896527 1198328809023
F23 Z 7529700046203 6436473794424 1805945874870
\end{verbatim}
\begin{verbatim}
F24 Z 8195720620673 7874038441382 818677653247
F25 Z 7350692466208 5885745197156 2088265267893
B0 Z 7855049136535 5381753677666 1867905750687
B1 Z 7991519028195 5637371047609 1704777462258
B2 U 4129178685513 1586783445930 3373068743931
B3 U 4112429824810 1795792246221 3302930565298
B4 U 4108123424201 1861536061729 3280279159384
B5 U 3328063100545 2913694682803 2933892850459
B6 U 4102170254985 1967644767285 3243127599466
B7 U 3422859190806 2932031006039 2921742246359
B8 U 4104401018481 1925212812997 3258072037552
B9 U 4843037016174 3820851202708 2434551669212
B10 U 4762418438985 3722861350898 2482790801009
B11 Z 7622862662302 6721359770832 1645477008406
B12 U 3364528208590 2932030969667 2924045566013
B13 U 4923822269911 3902962174274 2392727217802
B14 Z 7645448116118 6769026317409 1614632952044
B15 U 4804563923167 3782161253438 2454292390781
B16 Z 8318349570592 6485101995261 1213414887164
B17 Z 8117237247134 5910102025051 1536789578485
B18 Z 8146448498294 5966435986112 1497254596079
B19 Z 8090223148436 5810153650809 1581120495651
B20 Z 8242602306685 6227838896102 1347888780762
\end{verbatim}
\end{center}

\end{document}